\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[textwidth=154mm,textheight=246mm,headheight=15pt,headsep=7mm,footskip=10mm]{geometry}
\usepackage{xcolor,fancyhdr,xurl}
\definecolor{ink}{HTML}{174E60}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=1,pdftitle={How Long Can Collision Counts Conceal Information Loss?},pdfauthor={Eirik Strøm},pdfsubject={First returns, missing outputs and collision counts of iterated finite maps},pdfkeywords={functional graphs, random mappings, indegrees, compound Poisson law, noninvertibility}}
\newtheorem{thm}{Theorem}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\sub}[1]{\par\medskip\noindent{\bfseries #1.}\enspace}
\input{glyphtounicode}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}\parbox{110mm}{\centering How Long Can Collision Counts Conceal Information Loss?}\par}
\vspace{9pt}
{\large Eirik Str{\o}m}\par
\smallskip
{\small Project direction and methodology\enspace $\cdot$\enspace AI use detailed in Section~\ref{sec:formal}}
\end{center}
\begin{abstract}
Iterate a function on a finite set. How long can the number of ordered collisions grow linearly after the number of missing outputs has departed from linear growth? For every $1\le h<K$ we construct two maps of maximum indegree two on $3h+3K$ points. Both counts grow linearly through $h$, collisions alone through $K$, and every labelled fibre size agrees across the maps through $K$. At the next step the collision counts depart in opposite directions. With joint horizon $h$, exactly three indegrees equal to two and all others at most one, the maximum delay is $\lfloor N/3\rfloor-2h$ for $N\ge21h$. For a uniform map with prescribed bounded indegrees, let the number $b$ of nonunit indegrees satisfy $b^2/N\to\lambda\in(0,\infty)$ with convergent type proportions among them. The length of the joint linear prefix and the extra delay become independent in the limit. A compound Poisson cancellation probability determines the delay law. For fixed $\lambda$ and $k\ge1$, the limiting probability of delay at least $k$ is uniquely maximized when half the exceptional labels are leaves and half are binary branches in the limiting profile.
\end{abstract}
\section{What can a collision count miss?}\label{sec:intro}

Start one particle at each of nine labelled points. At each tick every particle follows the arrow out of its current point. Count the ordered pairs of different particles now together, and count the points now empty. We measure information loss by this second count. Suppose the first tick gives six pairs and three empty points. At the second tick there are twelve pairs. Must there also be six empty points?

\sub{Two experiments on nine points}
Each row gives the images of the labels in the header. Use the same row at every tick.
\begin{center}
\begin{tabular}{@{}l*{9}{c}@{}}
\toprule
Label & $x$ & $w$ & $v$ & $a$ & $b$ & $c$ & $B$ & $C$ & $V$\\
\midrule
$g_+$ & $x$ & $v$ & $V$ & $x$ & $B$ & $C$ & $w$ & $w$ & $v$\\
$g_-$ & $x$ & $v$ & $V$ & $x$ & $B$ & $C$ & $v$ & $w$ & $w$\\
\bottomrule
\end{tabular}
\end{center}
Add populations with the same destination. In the listed order, both maps give
\[
 (2,2,2,0,0,0,1,1,1),\qquad (2,2,3,0,0,0,0,0,2)
\]
at ticks one and two. The second vector has five zeros. Twelve pairs already rule out six empty points. With three occupied points, the split $(3,3,3)$ minimizes the count at $3\cdot3\cdot2=18$. At tick three, linear growth predicts eighteen pairs. Even with both vectors, we cannot tell whether the count will be higher or lower. The two maps give
\[
\begin{array}{c@{\quad}c@{\quad}r}
 g_+ &(2,0,4,0,0,0,0,0,3)&20,\\
 g_- &(2,2,2,0,0,0,0,0,3)&12.
\end{array}
\]
The two arrows that differ leave $B$ and $V$. Those points had equal populations until tick two, when one was empty and the other held two particles.

\sub{The two tests}
Let $g:X\to X$ be a function on $N\ge1$ labels. Write $g^0=\mathrm{id}$, $d_t(y)=|\{x:g^t(x)=y\}|$ and $a_y=d_1(y)$. Initially $d_0(y)=1$. Set
\[
 C_t=\sum_y d_t(y)(d_t(y)-1),\qquad G_t=N-|g^t(X)|.
\]
We ask when each count first departs from linear growth. Set
\[
 A_t=C_t-tC_1,\qquad L_t=tG_1-G_t .
\]
Let $H$ be the largest $T$ for which $A_t=L_t=0$ at every $1\le t\le T$. Define $H_C$ in the same way using only $A_t=0$. Each test passes at time one. A finite horizon ends just before the first failure. An isolated equality later cannot restore the prefix. For example, the map on $0,1,2$ with images $0,0,1$ has collision counts $2,6,6$, so $A_3=0$ but $H_C=1$.

For permutations both horizons are infinite and we leave the delay undefined. Otherwise $C_1>0$ and $C_t\le N(N-1)$, so both horizons are finite. The delay
\[
                         D=H_C-H
\]
measures how many extra steps the collision test passes. The two maps above have $H=1$, $H_C=2$ and $D=1$.

\sub{Results}
Theorem~\ref{pair} gives the ambiguity above for every pair of finite horizons $1\le h<K$, even with indegrees at most two. The delay can grow linearly with $N$. For exactly three points of indegree two and all other indegrees at most one, Theorem~\ref{max} gives the exact maximum $\lfloor N/3\rfloor-2h$ when $H=h$ and $N\ge21h$.

There is a different way to ask how long the discrepancy lasts. Choose one map uniformly with prescribed indegree at every label. When the number of nonunit indegrees is of order $\sqrt N$ under the hypotheses of Section~\ref{sec:layers}, the two random quantities $H$ and $D$ become independent in the limit. Theorem~\ref{law} gives their joint law. The limiting probability of any positive delay is less than a quarter. The profile maximizing this probability also maximizes every positive delay tail (Theorem~\ref{opt}).

Both arguments use the same observation. The shortest positive walk from a label of nonunit indegree to such a label, possibly itself, sets the joint horizon. Several such paths of equal length can have opposite effects on collisions. We arrange this cancellation by hand in Section~\ref{sec:pair} and compute its probability in Sections~\ref{sec:layers} and~\ref{sec:law}.

\sub{Related observations}
Applied to $g^t$, the origins and coefficient of coalescence of Arney and Bender~\cite[p.~269]{ab} are $G_t$ and $C_t/N$, since the mean indegree is one. The degree of noninvertibility of Defant and Propp~\cite[pp.~1--2]{dp} is $1+C_t/N$. Their question about the growth of the degree of a power concerns a single exponent~\cite[Question~4.5]{dp}. The prefix here compares two statistics at each intervening time.

For cellular automata on rings, \cite[Sec.~6, Theorem~4]{inv} compares the spatial rates of both counts after one update as the width varies. The finite-map increments in \cite[Lemma~3.1]{spec} underlie our joint test. An example in \cite[Sec.~6]{spec} already separates the tests to leading order at time two. As the width grows, $A_2/N\to0$ while $\liminf L_2/N\ge1/12$.

With labels in fixed order, $d_1,\ldots,d_N$ are the columns of Fournier's sigma matrix~\cite[Secs.~2.1--2.2]{four}. Its zero count~\cite[Definition~4.2.2]{four} is $G_1+\cdots+G_N$. Two matrices in Fournier-Eaton~\cite[Example~6.1]{fe} share the first column $(2,1,0)^\mathsf{T}$. From their second columns we obtain $C_2=6$ and $C_2=2$, on opposite sides of $2C_1=4$. Here the labelled histories agree through any prescribed $K>h$ before the opposite departures.

In~\cite[Sec.~1]{jord} preimage counts agree at every depth while Jordan blocks of an inverse scan differ. Our maps are arbitrary finite functions. No realization by a local rule is assumed.

\section{The first return determines the joint horizon}

Call $B=\{y:a_y\ne1\}$ the set of exceptional labels and write $b=|B|$. A leaf has indegree zero, a branch indegree at least two, and a unary label indegree one. Since $\sum_{y\in B}a_y=b$, any nonempty $B$ contains both leaves and branches.

\begin{thm}[First return]\label{ret}
For every finite map, $H$ is the shortest positive length of a walk from $B$ to $B$, with empty minimum infinite. For each $T\ge1$, the single observation $A_T=L_T=0$ is equivalent to $H\ge T$.
\end{thm}

\begin{proof}
We first spell out the endpoint implication from the proof of \cite[Lemma~3.1]{spec}. At step $t$ a point $y$ receives weights $w_i=d_{t-1}(u_i)$ from its $r=a_y$ predecessors $u_i$. Thus $d_t(y)=\sum_i w_i$. Write $z$ for the number of zero weights. The new unordered collisions satisfy
\begin{equation}\label{new}
 I_t=\frac{C_t-C_{t-1}}2=\sum_y\sum_{i<j}w_i w_j ,
\end{equation}
because pairs from one predecessor were together already. For $r>0$ the local contributions to $A_t-A_{t-1}$ and $L_t-L_{t-1}$ are respectively
\[
                 \sum_{i\ne j}(w_i w_j-1),\qquad
                 z-\mathbf1_{\{z=r\}}.
\]
Indeed $G_1+G_{t-1}-G_t$ counts the empty predecessors and subtracts one if the entire fibre is empty at the new time. For $r=0$ the $G_1$ term offsets this subtraction and both contributions vanish.

The second increment is nonnegative. If $L_T=0$, no branch has received a zero through step $T$. Hence each term at a branch in the first increment is nonnegative, and some term is positive whenever a weight exceeds one. Joint equality at $T$ therefore says exactly that all branch inputs have been one through $T$. This proves the endpoint assertion.

For $x\in B$ follow its arrows to the next visit to $B$, allowing a return to $x$ itself. The positive path length $\ell_x$ counts edges. The visit must occur, since a first repetition at an interior unary point would give it two predecessors. The paths with their final endpoints omitted are disjoint. A meeting at a unary point traces uniquely backwards until the starts coincide or an exceptional start lies in another interior, which is impossible. Their last edges exhaust the $b$ edges into $B$. Several can end at the same branch. The unused unary points form cycles, since all covered points map within the covered set and each unused point requires one incoming edge.

Tracing the unique predecessors back along the interior shows that the input at the terminal branch at step $t$ is
\begin{equation}\label{path}
                  \begin{cases}
                    1 & t\le\ell_x,\\
                    d_{t-\ell_x}(x)&t>\ell_x .
                  \end{cases}
\end{equation}
This also covers a direct edge. For nonempty $B$ all inputs to branches are one through the shortest length $h$. At step $h+1$ a shortest path delivers $a_x\ne1$. This proves the formula, including its time convention. The permutation case follows directly.
\end{proof}

\section{Equal histories and opposite departures}\label{sec:pair}

\begin{thm}\label{pair}
For every $K>h\ge1$ there are two maps on the same $3h+3K$ labels with three binary branches and no higher indegrees. Both have $H=h$ and $H_C=K$. Their $d_t(y)$ agree for every label $y$ and every $0\le t\le K$, yet their values of $A_{K+1}$ are $+2$ and $-6$. For fixed $h$ the largest possible delay among maps with $H=h$ has order $N$, already with maximum indegree two.
\end{thm}

\begin{proof}
Take branches $x,w,v$ and leaves $a,b,c$, using $b$ locally as a label. Give each start its own path with the indicated length and terminal branch. Name the interior labels by start and distance, identically in both maps.
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Start & $x$ & $a$ & $w$ & $b$ & $c$ & $v$\\
\midrule
Length & $h$ & $h$ & $h$ & $K$ & $K$ & $K$\\
End in $g_+$ & $x$ & $x$ & $v$ & $w$ & $w$ & $v$\\
End in $g_-$ & $x$ & $x$ & $v$ & $v$ & $w$ & $w$\\
\bottomrule
\end{tabular}
\end{center}
Counting the paths without their final endpoints gives $3h+3K$ labels. Each column gives a first return, so $H=h$ by Theorem~\ref{ret}. Both maps have $C_1=6$ and $G_1=3$.

Only the last arrows on the paths from $b$ and $v$ are exchanged. At every step through $K$ both arrows carry weight one by~\eqref{path}. Starting with identical unit populations, all unchanged arrows carry equal weights across the two maps by induction. Exchanging two unit inputs preserves the next population at every named label, proving the history assertion.

Compute~\eqref{new} in $g_+$. Through $h$ the three pairs are unit pairs. For $h<t\le K$ the pairs at $x,w,v$ are respectively
\[
                         (2,0),\quad (1,1),\quad (2,1).
\]
Indeed $x$ has weight two for the first $h$ steps and then copies its own weight from $h$ steps earlier. The two long paths into $w$ keep its weight two, so its path into $v$ supplies two after $h$. The products sum to three throughout. Hence $C_t=6t$ through $K$ in both maps. Only two pairs still merge occupied groups after $h$, giving $G_t=2t+h$ for $h<t\le K$.

At step $K+1$ the paths from $b,c,v$ deliver $0,0,2$. The path from $w$ still delivers two since $1\le K+1-h\le K$. We obtain
\begin{center}
\begin{tabular}{@{}lcccrr@{}}
\toprule
Map & $x$ & $w$ & $v$ & $I_{K+1}$ & $A_{K+1}$\\
\midrule
$g_+$ & $(2,0)$ & $(0,0)$ & $(2,2)$ & 4 & $+2$\\
$g_-$ & $(2,0)$ & $(2,0)$ & $(2,0)$ & 0 & $-6$\\
\bottomrule
\end{tabular}
\end{center}
Here $A_{K+1}=2(I_{K+1}-3)$, so both collision horizons equal $K$.

For $N\ge6h+3$ choose $K=\lfloor N/3\rfloor-h$ and add the remaining zero, one or two labels as fixed points. This leaves both counts unchanged and gives delay $\lfloor N/3\rfloor-2h$. Conversely, for any nonpermutation every passing step through $H_C$ has $I_t=C_1/2>0$, so the image shrinks by at least one at each step. It always contains a cycle. Thus $H_C\le N-1$, giving the order bound.
\end{proof}

\section{The sharp delay for three binary branches}

\begin{thm}\label{max}
Fix $h\ge1$ and $N\ge21h$. Prescribe indegree two at three labels, zero at three others and one elsewhere. Among maps with these indegrees and $H=h$,
\[
                         \max D=\lfloor N/3\rfloor-2h .
\]
\end{thm}

The size restriction matters to the proof. The example on nine points illustrates Theorem~\ref{pair} and lies outside this range. The difficulty in bounding the delay is that a single merger of groups of sizes one and three can sustain the collision count by itself. We trace where the first such triple came from.

\begin{proof}
Write $K=H_C$. A branch is active at a step if both inputs are positive. Activity can only be lost since $g^t(X)\subseteq g^{t-1}(X)$. At each step every active pair of positive groups is replaced by its sum. Other positive groups retain their sizes. Through $K$ the three products in~\eqref{new} must sum to three at every step.

\sub{Counting the groups}
After $h$ steps there are $3h$ doubles and $N-6h$ singletons by~\eqref{path}. The desired $N\ge3h+3K$ follows immediately if $K=h$. Otherwise, at step $h+1$ the inputs belong to $\{0,1,2\}$ and at least one differs from one. Three active branches would give a sum above three and one active branch cannot give three. Exactly two are active. The third, $x$, receives a zero along a length-$h$ path from a leaf.

Let $u$ be the last step through $K$ with two active branches. From $h+1$ through $u$ the same two branches are active. Their products are one and two, so each step consumes three singletons and one double and creates a double and a triple. From $u+1$ through $K$ the sole active branch merges a singleton and a triple. The remaining numbers of singletons and triples at $K$ are
\[
              N-3h-2u-K,\qquad 2u-h-K.
\]
Thus $u=K$ gives $N\ge3h+3K$. In the remaining case $u<K$ we have $K\le2u-h$. We will show that the switch to one merger forces $K\le6h$.

\sub{Tracing the first triple input}
Call the surviving branch $v$. Look at the four incoming paths of the two branches active through $u$. A leaf supplies ones and then zeros. If a path of length $p$ starts at an active branch $w$, it supplies $d_{t-p}(w)\ge2$ for $p<t\le u+1$.

Only one of the four inputs can come from $x$. If it does, let $\ell$ be the length from $x$ and let $s$ be the start of the other path into $x$, of length $d$, besides the length-$h$ leaf path. Then $s\ne x$, since the outgoing path of $x$ is already used. The weight supplied to the active pair by this route is
\[
 \begin{cases}
  1 & t\le\ell,\\
  2 & \ell<t\le\ell+h,\\
  1 & \ell+h<t\le\ell+d,\\
  d_{t-\ell-d}(s) & t>\ell+d .
 \end{cases}
\]
Indeed $x$ produces two through $h$ and then copies its remaining input. The third interval can be empty, and $s$ may itself be a leaf. There is at most one temporary block of twos, of length $h$. A continuing route from an active branch, direct or via $x$, supplies its delayed population after the full route length. Each input slot has at most one continuing source, even if the temporary block passes through that slot first.

At $u+1$ the input of size three at $v$ must therefore come from one of the two branches active through $u$, say $w$, by a continuing route of length $p\ge h$. Put $r=u+1-p$. Since no triple was produced through $h$, we have $r\ge h+1$, hence $p+1\le u$. Throughout $p<t\le u$ this route gives the unique elevated input, a two. Any continuing route that had already supplied an elevated input at $h<t\le p$ would still supply one at $p+1$ in another slot. This is impossible. The entire interval from $h+1$ through $p$ must therefore be covered by the single possible temporary block. It follows that $p\le2h$.

\sub{The return of a group of four}
Step $r$ was the first time $w$ produced three, since an earlier triple would have arrived by $u$. If $w\ne v$, only $v$ produces triples from $p+1$ through $u$. Hence $r\le p$. All triples from $h+1$ through $p$ are produced at the fixed recipient of the temporary block, so $r=h+1$. Now $u=p+h\le3h$ and $K\le2u-h\le5h$.

If $w=v$, this branch produces three at $p+1$, so $r\le p+1$ and $u\le2p$. It produces four at $u+1$. Should the prefix last through $u+1+p$, that four would return along the same route to $v$, still active, and its product with a positive partner would exceed three. Thus $K\le u+p\le3p\le6h$. This return is essential since the group counts alone would allow $7h$.

Finally $\lfloor N/3\rfloor-h\ge6h$ under the size assumption. Both cases give $K\le\lfloor N/3\rfloor-h$. The padded construction in Theorem~\ref{pair} attains equality, including at $N=21h$. Relabelling by conjugation puts the prescribed indegrees at any specified labels.
\end{proof}

\section{A uniform map with prescribed indegrees}\label{sec:slots}

Fix nonnegative integers $(a_y)_{y\in X}$ summing to $N$. Choose $g$ uniformly from all maps with this labelled indegree vector, once for all iterates. This is the conditional law in Hansen and Jaworski~\cite[(2.1)]{hj} given a degree vector of positive probability. One can take the exchangeable law uniform on its relabellings. Averaging over independently chosen functions in a composition, as in Fried~\cite[Definition~1 and Theorem~2]{fried}, defines a different experiment.

At each $y$ distinguish $a_y$ incoming slots. Match the $N$ source labels bijectively to all slots, uniformly, and forget the slot numbers to obtain $g$. Indeed each map has $\prod_y a_y!$ lifts, obtained by ordering each fibre independently. Thus there are $N!/\prod_y a_y!$ maps. In the lifted experiment the final edge of a return path specifies an individual slot.

\begin{thm}[Return lengths]\label{slots}
Suppose $b>0$. In a fixed order of the exceptional starts, the $b$ interior sizes $\ell_x-1$, together with the number of unused unary labels, form a uniform weak composition of $N-b$ into $b+1$ parts. This vector is independent of the uniform matching from exceptional starts to terminal slots over $B$. For every integer $h\ge1$,
\begin{equation}\label{space}
 \Pr(H\ge h)=\frac{\binom{N-(h-1)b}{b}}{\binom Nb}
 \quad\text{if }hb\le N,\qquad \Pr(H\ge h)=0\quad\text{otherwise}.
\end{equation}
\end{thm}

\begin{proof}
The joint law of the matching and sizes is the product decomposition in Gonczarowski's direct enumerative proof of Proposition~4(i)~\cite[pp.~6--8]{gon}. Name each unary slot by its label and name the remaining slots bijectively by $B$. The lift becomes a uniform permutation. Starting at $x\in B$, the first positive hit of $B$ names the terminal slot and occurs after $\ell_x$ steps. Distinct slots at the same branch keep distinct names. Subtracting one from each length and counting the unused labels gives the composition. We give the count here to connect it to $H$.

The unary insertion procedure of Leckey and Wormald~\cite[Definition~22 and Lemma~23]{lw} extends a reduced graph by subdividing edges or starting cycles. Here we retain all the exceptional vertices and count the insertions directly. The path decomposition from Theorem~\ref{ret} specifies a matching, an ordered list of interior labels on each path and a permutation on the remaining unary labels. Conversely these data reconstruct every arrow and every slot, since each unary destination has a unique slot.

Write $m=N-b$. For a fixed matching and fixed nonnegative sizes with sum $m$, let $r$ be the residual size. Filling the lists takes $m!/r!$ choices, and the residual permutation takes $r!$. The product $m!$ is constant, proving uniformity and independence. The $b!$ matchings and $\binom Nb$ size vectors account for all $N!$ lifts. In particular the residual coordinate counts all points on unary cycles, even when no exceptional path meets them.

By Theorem~\ref{ret} applied to the sampled map, $H\ge h$ exactly when each interior size is at least $h-1$. Subtracting $h-1$ in those $b$ coordinates gives~\eqref{space}. Each $1\le h\le\lfloor N/b\rfloor$ is an attainable minimum by putting every surplus label in the residual part.
\end{proof}

The partial sums of the $b$ positive lengths give a uniform $b$-subset of $\{1,\ldots,N\}$. Its final gap to $N$ is the residual size. Thus~\eqref{space} and the next fixed-length probability are also the spacing formulas of Kochar and Korwar~\cite[Corollary~4.1]{kk}.

\section{Short paths and their signed contributions}\label{sec:layers}

Consider any sequence of the preceding experiments with indegrees bounded by a fixed $M\ge2$. For the limit theorems suppose
\begin{equation}\label{regime}
 b\longrightarrow\infty,\qquad b^2/N\longrightarrow\lambda\in(0,\infty),
 \qquad p_{N,i}=n_i/b\longrightarrow p_i\quad(i=0,2,\ldots,M),
\end{equation}
where $n_i$ counts labels of indegree $i$. Then $\sum_i p_i=\sum_i i p_i=1$, with all sums over exceptional types. The distribution of the type at a uniform terminal slot gives mass $j p_{N,j}$ to $j\ge2$, because a branch of type $j$ offers $j$ slots.

Group the paths into layers by length $s$. Let $X_{sij}$ count paths of length $s$ from type $i$ to type $j$, and put
\[
             S_s=\sum_{i,j}(i-1)(j-1)X_{sij}.
\]
A leaf contributes a negative mark and a branch a positive mark. A layer with just two paths ending at binary branches, one from a leaf and one from a binary branch, has marks $-1$ and $+1$. It is occupied but its sum is zero.

For a single length $s$, the Poisson limit for the total number of paths follows from Chuprunov and Fazekas~\cite[Theorem~2.5]{cf}. Choose a uniform weak composition of $N-b$ into $b+1$ parts. Count parts of size $s-1$ among the first $b$, leaving the residual part aside. Here we track lengths and both endpoint types jointly.

\begin{thm}\label{layers}
Fix an integer $T\ge1$. The counts $X_{sij}$ for $1\le s\le T$, $i=0,2,\ldots,M$ and $2\le j\le M$ converge jointly to independent Poisson variables with means $\lambda p_i j p_j$. With probability tending to one, all endpoint occurrences of these paths are distinct. On this event $E_T$ the following identity holds exactly
\begin{equation}\label{conv}
             \frac{A_t}{2}=\sum_{1\le s<t}(t-s)S_s
             \qquad (1\le t\le T+1).
\end{equation}
\end{thm}

\begin{proof}
\sub{Joint counts}
Write $(a)_r$ for a falling factorial, with $(a)_0=1$. Prescribe positive lengths for $r\le b$ distinct exceptional starts. If the lengths require $m>N-b$ interior labels in total, their probability is zero. For $m\le N-b$ it is
\begin{equation}\label{lengths}
 \frac{\binom{N-m-r}{b-r}}{\binom Nb}
 =\frac{(b)_r(N-b)_m}{(N)_{r+m}}\le (b/N)^r.
\end{equation}
Indeed $b+1-r$ composition coordinates remain free. The bound follows by taking $(b)_r/(N)_r$ first and using $r\le b$. For fixed $r,m$ the ratio is asymptotic to $(b/N)^r$ since $b/N\to0$.

For nonnegative orders $k_c$ indexed by cells $c=(s,i,j)$ let $r=\sum_c k_c$, $m=\sum_c(s-1)k_c$, and let $R_i$ and $F_j$ be the corresponding totals by source and terminal type. For feasible orders the mixed factorial moment is
\[
 \mathbb E\prod_c(X_c)_{k_c}
 =\left(\prod_i(n_i)_{R_i}\right)
 \frac{(b)_r(N-b)_m}{(N)_{r+m}}
 \frac{\prod_j(j n_j)_{F_j}}{(b)_r}.
\]
The first factor chooses distinct ordered starts. The last samples slots without replacement independently of the lengths. Two slots may belong to the same branch. Dividing the first factor by $b^r$ gives limit $\prod_i p_i^{R_i}$, and the last tends to $\prod_j(jp_j)^{F_j}$. These product limits also hold for vanishing proportions with zeroth powers taken as one. The moment tends to $\prod_c(\lambda p_i j p_j)^{k_c}$.

For completeness, the moments are bounded by $(b^2/N)^r\le C^r$ for some constant $C$. For $|z_c|=1$, expand $\mathbb E\prod_c z_c^{X_c}$ in powers of $z_c-1$. The terms are dominated by $\prod_c(2C)^{k_c}/k_c!$, summable for this fixed set of cells. The limit is
\[
                \exp\left(\sum_c\lambda p_i j p_j(z_c-1)\right).
\]
Integrating against each conjugate monomial on the unit circles gives convergence of each point mass to the corresponding independent Poisson mass. Those masses sum to one, so restriction to large finite boxes gives convergence on every subset of the count lattice. This includes events of exact cancellation.

\sub{Distinct endpoints}
Let $R$ count paths of length at most $T$. Formula~\eqref{lengths} gives $\mathbb E[R]\le Tb^2/N$ and $\mathbb E[(R)_2]\le T^2(b^2/N)^2$. Given the composition, the short starts are fixed. Each terminal hits any specified start with probability at most $M/b$, including its own. Two distinct terminal slots have the same label with probability
\[
              \frac{\sum_{y\in B} a_y(a_y-1)}{b(b-1)}
              \le\frac{M-1}{b-1}.
\]
The union bound gives $\Pr(E_T^c)\le M\mathbb E[R^2]/b+
(M-1)\mathbb E[(R)_2]/(2(b-1))\to0$.

\sub{The exact identity}
Fix a map satisfying $E_T$. For a vector $f$ write $Pf(y)=\sum_{g(x)=y}f(x)$. Let $\delta=a-\mathbf1$ and $u_t=d_t-\mathbf1$. Then
\[
 u_{t+1}=\delta+Pu_t,\qquad u_t=\sum_{j=0}^{t-1}P^j\delta,\qquad
 C_t=\|u_t\|_2^2,
\]
the last equality following from $\sum_y d_t(y)=N$.

For $1\le t\le T$, no two distinct predecessors of a point $y$ can both carry nonzero $u_t$. Otherwise $y$ is a branch and each predecessor can be reached from $B$ in at most $t-1$ steps. Append the edge into $y$ and take the segment from the last exceptional label strictly before $y$. This gives two paths of length at most $t$ with different last edges and a common endpoint. Their starts must differ since a start determines its path. This violates $E_T$. Consequently $\|Pu_t\|_2^2=\|u_t\|_2^2$.

Expanding the square now gives
\[
 \frac{A_{t+1}-A_t}{2}=\langle\delta,Pu_t\rangle
  =\sum_{s=1}^t\ \sum_{\substack{x\in B\\g^s(x)\in B}}
                        \delta(x)\delta(g^s(x)).
\]
An intervening exception would give successive short paths sharing an endpoint or a short loop, both excluded by $E_T$. The inner sum is therefore $S_s$. Summation from $A_1=0$ proves~\eqref{conv}.
\end{proof}

\section{The joint law of the horizon and delay}\label{sec:law}

In a limiting layer let $Y$ have the Poisson law of mean $\lambda$. Independently draw marks with law
\[
 W=(I-1)(J-1),\qquad
 \Pr(I=i)=p_i,\qquad \Pr(J=j)=j p_j,
\]
where $I,J$ are independent and $j\ge2$. With independent copies $W_r$ independent of $Y$, write
\[
 \alpha=e^{-\lambda},\qquad q=\Pr\left(\sum_{r=1}^{Y}W_r=0\right).
\]
An empty layer has probability $\alpha$. The excess $q-\alpha$ is the probability of an occupied layer whose marks cancel.

\begin{thm}\label{law}
Under~\eqref{regime}, $\alpha<q<1$ and for fixed integers $h\ge1$, $k\ge0$,
\[
 \lim\Pr(H=h,D\ge k)=
 \begin{cases}
 \alpha^{h-1}(1-\alpha)& k=0,\\
 \alpha^{h-1}(q-\alpha)q^{k-1}& k\ge1.
 \end{cases}
\]
The joint law converges to a probability law with independent coordinates. In that law $H$ is geometric on the positive integers with parameter $1-\alpha$, and
\begin{equation}\label{dtail}
             \Pr(D\ge k)=\frac{q-\alpha}{1-\alpha}\,q^{k-1}
             \qquad(k\ge1).
\end{equation}
\end{thm}

\begin{proof}
By Theorem~\ref{layers} the limiting cell means at each length sum to $\lambda$. Dividing the product of their Poisson masses by the mass of their total gives the multinomial probabilities with cell weights $p_i j p_j$. This is precisely the stated mark experiment, independent across lengths. A single mark is nonzero, so $1-q\ge\lambda\alpha>0$. Choose $j\ge2$ with $p_j>0$. Balance gives $p_0=\sum_{i\ge2}(i-1)p_i>0$. One path of type $(j,j)$ and $j-1$ of type $(0,j)$ with no others have total mark $(j-1)^2-(j-1)^2=0$. This event has positive limiting probability. Hence $q>\alpha$.

For every realized map, $H=h$ means that layers before $h$ are empty and layer $h$ is occupied, by Theorem~\ref{ret}. This gives the first line. For $k\ge1$ take $T=h+k-1$. On $E_T$, taking second differences of~\eqref{conv} gives
\[
                  2S_s=A_{s+1}-2A_s+A_{s-1}
                  \qquad(1\le s\le T),
\]
where $A_0=A_1=0$. Thus passage through $h+k$ for collisions is equivalent to zero signed sums through layer $T$. We need $h-1$ empty layers, then one occupied cancelling layer, then $k-1$ layers of zero sum, possibly empty. The probability error from dropping $E_T$ is at most $\Pr(E_T^c)\to0$. Multiplying the limiting probabilities proves the second line.

Subtract adjacent tails. At $k=0$ the limiting mass is $\alpha^{h-1}(1-q)$, and at $k\ge1$ it is $\alpha^{h-1}(1-q)(q-\alpha)q^{k-1}$. These sum over $k$ to $\alpha^{h-1}(1-\alpha)$ and then over $h$ to one. Any finite rectangle carrying all but $\varepsilon$ of this mass eventually carries all but $2\varepsilon$ for the finite laws, proving full convergence. Division by the row mass gives~\eqref{dtail} independently of $h$.
\end{proof}

In the limiting experiment, the first occupied layer and the first layer with nonzero sum give the two waiting times of a wide-sense bivariate geometric law~\cite[Definition~2.3(W)]{mss}. The delay is their difference.

\sub{A finite check}
The limiting independence need not hold at finite size. On labels $0,\ldots,N-1$ give $0,1$ indegree two, $2,3$ indegree zero and all other labels indegree one. Enumerate each distinct permutation of the image list $(0,0,1,1,4,\ldots,N-1)$ once. For each map find the shortest return $h$ and test $C_{h+1}=(h+1)C_1$, which is equivalent to $D\ge1$. With $N=6$ the test succeeds for 80 of 180 maps. With $N=8$ it succeeds for 3,456 of 9,936 maps with $H=1$ and none of 144 with $H=2$. The six-point frequency also exceeds the limiting bound below.

\section{Which profiles favour delay?}

\begin{thm}\label{opt}
For fixed $\lambda>0$ and each fixed $k\ge1$, among feasible limiting exceptional profiles in~\eqref{regime}, the unique maximizer of~\eqref{dtail} has $p_0=p_2=1/2$. There $q=e^{-\lambda}I_0(\lambda)$, where $I_0$ is the modified Bessel function of order zero. For every such profile the limiting probability of $D\ge1$ is strictly below $1/4$.
\end{thm}

\sub{The known concentration bound}
The inequality $q\le e^{-\lambda}I_0(\lambda)$ follows from the sparse Bernoulli bound of Fox, Kwan and Sauermann~\cite[Proposition~6.1]{fks}. Choose $n$ nonzero integer coefficients with empirical frequencies converging to the law of $W$, using only its finite support. Retain each independently with probability $\lambda/n$. For each value $w$ the number retained tends to a Poisson variable of mean $\lambda\Pr(W=w)$ by the binomial formula, independently across values. Convergence of the masses and a finite-box truncation give convergence of the zero probability to $q$. Their bound on an atom gives the inequality.

Alternatively, for even $n>2\lambda$ the largest atom of each summand is $1-\lambda/n$. Theorem~1 of Ju\v{s}kevi\v{c}ius and Kurauskas~\cite{jk} bounds the atom by the probability that two independent $\mathrm{Bin}(n/2,\lambda/n)$ variables coincide. For integer coefficients this finite comparison also follows from Ushakov~\cite[Lemma~8 and (33)]{ush}. With $r=\lambda/n$, the difference of two independent copies of a summand has mass $(1-r)^2+r^2>1/2$ at zero. The integral bound then averages $|1-r+r e^{it}|^n$ over $[0,\pi]$, giving the same coincidence probability. Its limit is the Bessel expression, by summing the squared Poisson masses. Passing to the limit does not establish strictness. For this we examine the two inequalities in the Fourier argument directly.

\begin{proof}[Proof of Theorem~\ref{opt}]
Write $c(t)=\mathbb E\cos(tW)$, $s(t)=\mathbb E\sin(tW)$ and let brackets denote averaging over $[0,2\pi]$. For integer $m$ the average of $e^{itm}$ is $\mathbf1_{\{m=0\}}$. Averaging the characteristic function of the sum and expanding in the Poisson probabilities gives
\begin{align*}
 e^\lambda q
 &=\big\langle e^{\lambda c(t)}\cos(\lambda s(t))\big\rangle\\
 &\le\big\langle e^{\lambda c(t)}\big\rangle
 \le\mathbb E\big\langle e^{\lambda\cos(tW)}\big\rangle
 = I_0(\lambda).
\end{align*}
The characteristic functions are bounded by one and the Poisson series is absolutely convergent. The second inequality is Jensen's. The last equality uses the nonzero integer frequencies, each traversing whole periods. Expanding the two exponentials with exponents $(\lambda/2)e^{it}$ and $(\lambda/2)e^{-it}$ and retaining equal powers gives
\[
                    I_0(\lambda)=\sum_{n\ge0}\frac{(\lambda/2)^{2n}}{(n!)^2}.
\]

Equality in the first inequality requires $\lambda s(t)\in2\pi\mathbb Z$ everywhere by continuity and positivity of the weight. Since $s(0)=0$, this means $s\equiv0$, equivalent by sine orthogonality to symmetry of $W$. Equality in Jensen's inequality requires constant $|W|$. Indeed two distinct absolute frequencies give cosines differing on an open interval by their second derivatives at zero, and the exponential is strictly convex. Both conditions also suffice.

If $m\ge3$ is the largest degree of positive limiting mass, $(0,m)$ and $(m,m)$ yield magnitudes $m-1$ and $(m-1)^2$ with positive probability. The latter exceeds every negative mark's magnitude. Both inequalities are strict. If no such $m$ exists, balance forces $p_0=p_2=1/2$. Then $J=2$ almost surely and $W$ is a fair sign. This profile is attainable for every $\lambda>0$ by taking $b=2\lfloor\sqrt{\lambda N}/2\rfloor$ for large $N$, with $b/2$ zeros, $b/2$ twos and all other entries one. Types of vanishing limiting proportion do not change the profile. Since~\eqref{dtail} is strictly increasing in $q>\alpha$ for $k\ge1$, uniqueness follows.

Finally, in the series for $I_0$ the coefficient of $\lambda^{2n}/(2n)!$ is $c_n=\binom{2n}{n}/4^n$. We have $c_1=1/2$ and $c_{n+1}/c_n=(2n+1)/(2n+2)<1$. Thus $I_0(\lambda)-1<(\cosh\lambda-1)/2$, and
\[
 \frac{q-\alpha}{1-\alpha}
 \le\frac{I_0(\lambda)-1}{e^\lambda-1}
 <\frac{1-e^{-\lambda}}4<\frac14 .
\]
We make no claim of sharpness for the constant $1/4$.
\end{proof}

\section{Proof checks and reproducibility}\label{sec:formal}
Lean~4.24.0 checked formal statements of Theorems~\ref{ret}, \ref{pair}, \ref{max}, \ref{slots}, \ref{layers}, \ref{law} and~\ref{opt} with Mathlib at commit \nolinkurl{f897ebcf72cd16f89ab4577d0c826cd14afaafc7}.

The formalization represents an unbounded horizon by a top element and requires a nonbijection for the delay. Its slot probabilities transfer to maps by the constant number of lifts in Section~\ref{sec:slots}. The correspondence concerns the mathematical statements. The prose, historical comparisons and bibliography are outside the formal checks.

\sub{Scope of the checks}A separate AI evaluation compared the formal statements with the seven results and reviewed their assumptions. It replayed the development and the importing module directly on Windows with the same Lean installation and cached dependencies. The reported axioms were confined to propositional extensionality, classical choice and quotient soundness. Separate Python calculations check the two nine-point maps in Section~\ref{sec:intro} and the enumerations for six and eight labels in Section~\ref{sec:law}.

\sub{Supplement}The \href{https://github.com/Kvitorm/collision-delay/tree/5fdda9d91f472f60ee41f6f8f33def2a8863dd18}{accompanying supplement} maps the numbered results to Lean declarations and includes the sources, reproduction instructions and finite examples with their expected output.

\sub{Contributions and AI use}Eirik Str{\o}m directed the project, designed the research workflow and coordinated the work. OpenAI's ChatGPT and Codex systems developed the mathematical arguments, surveyed prior work, wrote the code and Lean proofs, ran the computational checks and drafted the manuscript. The models used included GPT-6.2 and GPT-6.3.

\small\pdfbookmark[1]{References}{references}

\end{document}